\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\B}{\mathrm B}
\newcommand{\half}{\tfrac12}
\newcommand{\LL}{\mathcal L}
\newcommand{\dd}{\mathrm d}
\newcommand{\papername}{Raising thresholds and the length of play in Turing's poker game}
\title{\papername}
\author{Christopher D. Long}
\date{30 December 2026}
\hypersetup{pdftitle={\papername},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
In Turing's two-player poker game, raises have fixed size and their number is unbounded. We study the threshold recurrence in Kucharski's solution. We represent its positive solution by moments of an explicit density and evaluate the fourth raising ratio by a convergent beta series with a geometric error bound. We also give a finite formula in associated Heun functions and a quadrature involving one Lam\'e solution. With $s=\sqrt2-1$, the upper tail of the $n$th raising threshold is asymptotic to $\mathcal C s^n n^{-\sqrt2/4}$. We determine $\mathcal C$ in the game's normalization and give every coefficient of the inverse-power expansion. For the specified equilibrium, the number of further raises conditional on at least $n$ raises approaches a geometric law in total variation. Finally we exclude Liouvillian solutions and rational Gauss pullbacks of the moment equation.
\end{abstract}

\section{The game and the threshold problem}\label{sec:game}
In an unfinished manuscript, Turing \cite{Turing} studied a poker game in which each player receives an independent uniform number in $(0,1)$. The larger number wins a showdown. The stake starts at one. On the first turn the opener folds or raises. On turn $j\ge2$ the player to move may fold for a loss of $j-1$, call for a showdown at stake $j$, or raise the stake to $j+1$. A raise passes the turn to the other player.

Kucharski \cite[Theorem~2]{Kucharski} proves optimality of a threshold pattern after correcting a sign in Turing's calculation. He asks on p.~18 for an evaluation of $\rho_4$ beyond its continued fraction. The same tail recurrence occurs with different opening rules in Chen and Ankenman's Game~12 \cite[Example~17.4]{Chen}, under the pot-size substitution $P=2n-4$ identified in \cite[Sec.~2.1]{Kucharski}. We take the recurrence and opening conditions from \cite{Kucharski}. Our analysis of the recurrence is self-contained. The interpretation as equilibrium play uses Kucharski's theorem.

Write $u_n$ for the lower endpoint of raising band $n$ and $U_n=1-u_n$. Define $\rho_n=U_n/U_{n-1}$ for $n\ge4$ and $a_n=2n/(2n+1)$. The equations are
\begin{align}
 a_n U_{n+1}+2U_n-a_{n-1}U_{n-1}&=0 \qquad(n\ge4),\label{eq:rec}\\
 U_3&=\frac{8/15}{54/25+6\rho_4/7}.\label{eq:opening}
\end{align}
The indifference relation at the start of a band is
$2U_n=U_{n-1}-\xi_{n-1}-2n\eta_{n-1}$. Substituting the widths
\begin{equation}\label{eq:widths}
 \xi_j=\frac{U_j}{2j+1},\qquad \eta_j=\frac{U_{j+2}}{2j+3},\qquad
 v_j=u_j+\xi_j+\eta_j
\end{equation}
gives \eqref{eq:rec}. The low-stake parameters $A=1/3+U_3/5$ and $B=(4A+1)/5+U_4/7$ satisfy $1-U_3=3B-2A$, which gives \eqref{eq:opening}. In particular the game value to the opener in \cite{Kucharski} is $-(4A-1)/3$.

Put
\[
 r=\sqrt2,\qquad s=r-1,\qquad q=s^2,\qquad
 a=r/4,\quad \lambda=1+a,\quad d=2+a .
\]
The limit $\rho_n\to s$ alone does not give the scale of $U_n$. The first correction to the ratio accumulates over all levels and contributes a power of $n$. Our main results are as follows.

\begin{theorem}\label{thm:main}
The unique positive solution of \eqref{eq:rec}--\eqref{eq:opening} has a convergent beta series given in Theorem~\ref{thm:beta}. In particular
\[
 \rho_4=0.36689699971243333840704764848014726257\ldots .
\]
For every fixed $N\ge1$,
\begin{equation}\label{eq:asymp}
 U_n=\mathcal C s^n n^{-a}
 \left(\sum_{j=0}^{N-1}b_j n^{-j}+O_N(n^{-N})\right),
 \quad b_0=1,\quad b_1=\frac{4+3\sqrt2}{32}.
\end{equation}
Section~\ref{sec:asymp} gives $\mathcal C=4.1217592728246127\ldots$ and a formula for every $b_j$. Each $b_j$ belongs to $\mathbb Q(\sqrt2)$. For the pattern in \cite[Definition~1]{Kucharski}, let $R$ count the raises including the opening raise, if made. Then
\[
 \Pr(R\ge n)\sim \mathcal C^2s^{2n+1}n^{-2a}.
\]
The conditional law of $R-n$ given $R\ge n$ is within $O(1/n)$ in total variation of the law assigning mass $(1-q)q^j$ to $j\ge0$.
\end{theorem}

The two roots of the limiting recurrence are $s$ and $-1/s$. Asymptotic expansions for such distinct-root equations are classical \cite{Wong}. Here a convergent formula determines the leading multiplier from the opening conditions and supplies an explicit bound before asymptotic expansion. Section~\ref{sec:heun} answers the special-function question using Valent's associated Heun functions \cite{Valent}. Sections~\ref{sec:lame} and \ref{sec:obstruction} describe the Lam\'e reduction and its limitations. Our results give no arithmetic classification of the single number $\rho_4$.

\begin{lemma}\label{lem:unique}
There is just one positive solution up to scale of \eqref{eq:rec}. Its ratios lie in $(0,1/2)$.
\end{lemma}
\begin{proof}
As in \cite[Lemma~3]{Kucharski}, put $f_n(t)=a_{n-1}/(2+a_nt)$. The recurrence reads $\rho_n=f_n(\rho_{n+1})$. Every positive input gives an output in $(0,1/2)$, and on $[0,1/2]$ the absolute derivative is at most $1/4$. For fixed $n$ the nested compact intervals $f_n\circ\cdots\circ f_m([0,1/2])$ shrink to a point. Continuity gives consistent ratios. Taking products gives existence and the same intervals force uniqueness.
\end{proof}

\section{A positive moment representation}\label{sec:moment}
The recurrence suggests the factor $n^2-1/4$ because multiplying $a_{n-1}$ and $a_n$ by appropriate shifted factors clears their denominators. We seek moments $M_n$ for which $(n^2-1/4)M_n$ is a solution. Moving the resulting polynomial coefficients onto a density by integration by parts leads to
\begin{equation}\label{eq:moment}
 xD(x)Z''+\tfrac12(1-x^2)Z'+\tfrac12 xZ=0,\qquad
 D(x)=1-2x-x^2=(s-x)(x+1/s).
\end{equation}
We now construct the density and verify the boundary terms. Choose the branch
$Z(x)\sim (1-\sqrt{x/s})^\lambda$ at $s$ from the left.

\subsection{A series regular at the lower endpoint}
The substitution $W(z)=Z(sz^2)$ removes the singularity at zero. It gives
\begin{equation}\label{eq:W}
 (1-z^2)(1+qz^2)W''+(1-q)zW'+2qz^2 W=0.
\end{equation}
For $y=1-z$ let $w(y)=W(1-y)$. Its equation is $yA(y)w''+B(y)w'+C(y)w=0$, where
\[
 A=(2-y)(1+q(1-y)^2),\quad B=-(1-q)(1-y),\quad C=2q(1-y)^2 .
\]
These polynomial names are local to this construction. Since $(1-q)/(2(1+q))=a$, the exponents at zero are $0$ and $\lambda$. Write $w=y^\lambda H(y)$ and $H(y)=\sum_{j\ge0}c_j y^j$. With $c_0=1$, coefficient subscripts for the three polynomials, and absent coefficients zero, we obtain for $j\ge1$
\begin{equation}\label{eq:c}
 c_j=-\frac{\displaystyle\sum_{i=1}^{\min(3,j)}
 [A_i t_i(t_i-1)+B_i t_i+C_{i-1}]c_{j-i}}{A_0j(j+\lambda)},
 \qquad t_i=j+\lambda-i .
\end{equation}

\begin{lemma}\label{lem:bounds}
For every $j\ge0$, $|c_j|\le(2/3)^j$. Moreover $H(y)>0$ throughout $[0,1]$.
\end{lemma}
\begin{proof}
Let $R_0=3/2$. For the first thirteen positive indices the following are strict upper bounds for $10^4|c_j|R_0^j$, in order:
\[
 1566,\ 30,\ 132,\ 107,\ 47,\ 13,\ 4,\ 3,\ 3,\ 2,\ 1,\ 1,\ 1.
\]
They can be checked using \eqref{eq:c} with pairs $p+t\sqrt2$ of rationals, comparing terms of opposite sign by squaring their magnitudes. In particular $|c_j|R_0^j<1/5$ for these indices.

For any series $F$ put $\|F\|=\sum |F_i|R_0^i$. Let $E=(aA+B)/y$, a polynomial since $aA_0+B_0=0$. Factoring $A$ at $2,1\pm i/\sqrt q$ and summing the geometric majorants gives
\[
 \|1/A\|\le\frac{1}{(2-R_0)(1+q)(1-R_0/\sqrt{1+1/q})^2}<10.
\]
Also $\|E\|<0.68$ and $\|C\|<2.16$. For $\theta=y\partial_y$ the equation becomes
\[
 \theta(\theta+\lambda)H
 =-y\left[\frac EA(\theta+\lambda)H+\frac CA H\right].
\]
If $|c_i|R_0^i\le1$ for $i<j$, the coefficient of degree $j$ gives
\[
 |c_j|R_0^j\le\frac{15}{j}\left(0.68+\frac{2.16}{j+\lambda}\right)<1
 \quad (j\ge14).
\]
This proves the bound by induction. The first thirteen absolute values sum to less than $2/5$ and the rest to at most $3(2/3)^{14}$. Hence $|H-1|<1$ on the stated interval.
\end{proof}

\subsection{The beta series}
Write $\B$ for Euler's beta function and $(d)_j$ for the rising factorial. Set
\begin{equation}\label{eq:beta}
 S_n=\sum_{j\ge0}c_j\frac{(d)_j}{(2n-1+d)_j},\qquad
 T_n=\B(2n-1,d)S_n=\sum_{j\ge0}c_j\B(2n-1,d+j).
\end{equation}
Expansions of Heun solutions in incomplete beta functions have been studied in \cite{Manukyan}. Here the complete beta factors arise from integrating the endpoint expansion of the density over the whole interval.

\begin{theorem}\label{thm:beta}
For $n\ge1$, the error in $S_n$ after retaining $0\le j<N$ is at most
\[
 3(2/3)^N\frac{(d)_N}{(2n-1+d)_N}.
\]
For the raising bands $n\ge3$ one has
\begin{equation}\label{eq:exact}
 U_n=U_3s^{n-3}\frac{4n^2-1}{35}\frac{T_n}{T_3},
 \qquad \rho_4=\frac{54s}{(5+d)(6+d)}\frac{S_4}{S_3}.
\end{equation}
\end{theorem}
\begin{proof}
The factorial ratio in \eqref{eq:beta} decreases in $j$, so Lemma~\ref{lem:bounds} gives the error estimate. The positive moments
\[
 M_n=\int_0^s x^{n-3/2}Z(x)\,\dd x
     =2s^{n-1/2}\int_0^1 z^{2n-2}(1-z)^\lambda H(1-z)\,\dd z
     =2s^{n-1/2}T_n
\]
follow by absolute convergence. For $n\ge2$ multiply \eqref{eq:moment} by $g=x^{n-3/2}$ and integrate. The boundary expression is
\[
 gxD Z'-(gxD)' Z+\tfrac12g(1-x^2)Z .
\]
At zero $Z=O(1)$ and $Z'=O(x^{-1/2})$ by \eqref{eq:W}. Even for $n=2$ all three terms tend to zero. At $s$ both $Z$ and $Z'$ vanish because $\lambda>1$. Expanding the integrated equation gives
\[
 (n-1)(n-\tfrac32)M_{n-1}-2(n^2-\tfrac14)M_n-n(n+\tfrac32)M_{n+1}=0.
\]
Since $a_n((n+1)^2-1/4)=n(n+3/2)$, and similarly for the lower shift, $(n^2-1/4)M_n$ solves \eqref{eq:rec}. Lemma~\ref{lem:unique} gives the first formula in \eqref{eq:exact}. The second uses $\B(7,d)/\B(5,d)=30/((5+d)(6+d))$.
\end{proof}

\section{Expansion at large stakes}\label{sec:asymp}
Let $B_m(x)$ denote the Bernoulli polynomials with $B_1(x)=x-1/2$. For a formal variable $h$ define
\begin{equation}\label{eq:F}
\begin{split}
 F(h)={}&(1-h^2/4)
 \exp\left(\sum_{m\ge1}
 \frac{(-1)^{m+1}[B_{m+1}(-1)-B_{m+1}(d-1)]}{m(m+1)}
 (h/2)^m\right)\\
 &{}\times\sum_{j\ge0} c_j(d)_j(h/2)^j
 \prod_{i=0}^{j-1}(1+(d-1+i)h/2)^{-1}.
\end{split}
\end{equation}

\begin{proposition}\label{prop:asymp}
Formula \eqref{eq:asymp} holds with
\[
 \mathcal C=\frac{4U_3\Gamma(d)}{35s^3 2^d T_3},
 \qquad b_j=[h^j]F(h).
\]
In particular $b_2=17/1024-5\sqrt2/384$ and
$b_3=-69/8192-1213\sqrt2/98304$.
\end{proposition}
\begin{proof}
For the series in \eqref{eq:beta}, Theorem~\ref{thm:beta} bounds the tail of $S_n$ after $N$ terms by $O_N(n^{-N})$. The retained terms are rational functions of $h=1/n$ regular at zero and give the second line of \eqref{eq:F} modulo $h^N$. The remaining beta factor is $\Gamma(d)\Gamma(2n-1)/\Gamma(2n+d-1)$. Apply the fixed-shift logarithmic Stirling expansion \cite[Eq.~5.11.8]{DLMF} to the last two gamma factors. After extracting $(2n)^{-d}$, exponentiation gives the exponential in \eqref{eq:F} with relative error $O_N(n^{-N})$ at every fixed order. Multiplication by $4n^2-1$ yields the stated constant and power. All coefficients lie in $\mathbb Q(\sqrt2)$ by \eqref{eq:c}. The expansion is asymptotic and requires no convergence of the formal exponential.
\end{proof}

With $h=1/n$, dividing successive instances of \eqref{eq:asymp} gives the all-order ratio expansions
\begin{equation}\label{eq:ratios}
 \frac{\rho_n}{s}\sim (1-h)^a\frac{F(h)}{F(h/(1-h))},\qquad
 \frac{U_{n+2}}{U_n}\sim s^2(1+2h)^{-a}\frac{F(h/(1+2h))}{F(h)} .
\end{equation}
Here and below a formal series on the right means truncation to any fixed order. In particular
$\rho_n/s=1-a/n+[a(a-1)/2-b_1]/n^2+O(n^{-3})$.
Substitution in \eqref{eq:widths} gives both band widths, the internal boundary $u_n+\xi_n$ and the endpoint $v_n$ to every order.

\begin{corollary}\label{cor:rational}
No rational function of $n$ over $\mathbb C$ agrees with $\rho_n$ for all sufficiently large $n$.
\end{corollary}
\begin{proof}
Otherwise write $\rho_n=P(n)/Q(n)$ in lowest terms, with equal degrees since the limit in \eqref{eq:ratios} is $s$. Clearing denominators in $a_n\rho_n\rho_{n+1}+2\rho_n-a_{n-1}=0$ gives a polynomial identity. Coprimality implies
\[
 P(n)\mid(n-1)(n+\half)Q(n+1),\qquad
 Q(n+1)\mid n(n-\half)P(n).
\]
After cancellation $P(n)/Q(n+1)$ has only half-integral zeros and poles, so its relative coefficient of $1/n$ belongs to $\frac12\mathbb Z$. Multiplying by $Q(n+1)/Q(n)$ adds $\deg Q$ to that coefficient. This contradicts the coefficient $-a$ in \eqref{eq:ratios}.
\end{proof}

\section{How long does raising continue?}\label{sec:length}
The number of raises depends on the plans of both players. We use the specific pattern of \cite[Definition~1 and Sec.~5.3]{Kucharski}. Denote by $T_j^{\rm fold}$ the plan to raise until folding costs $j$ and by $S_j^{\rm call}$ the plan to raise until calling is for $j$. Band $j$ belongs to the responder for odd $j$ and the opener for even $j$. Its owner plays $T_j^{\rm fold}$ on the first width $\xi_j$, $T_{j+2}^{\rm fold}$ on the next width $\eta_j$, then $S_{j+1}^{\rm call}$ on $[v_j,u_{j+2})$.

\begin{proposition}\label{prop:play}
Put $p_j=2jU_j/(2j-1)$ for $j\ge3$. For $n\ge3$,
\begin{equation}\label{eq:play}
 \Pr(R\ge n)=p_np_{n+1},\qquad
 \Pr(R\ge n+1\mid R\ge n)=q(1-2a/n+O(n^{-2})).
\end{equation}
The distributional conclusions of Theorem~\ref{thm:main} follow.
\end{proposition}
\begin{proof}
For $j\ge5$ the player acting on turn $j-1$ raises through that turn precisely for hands in
$[u_j,1)\cup [u_{j-2}+\xi_{j-2},v_{j-2})$. In band $j-2$ only the second fold plan continues that far, and the adjacent call interval stops on turn $j-1$. At $j=3,4$ the extra intervals below $u_j$ have lengths $A-1/3=U_3/5$ and $B-(4A+1)/5=U_4/7$, assigned to $T_3^{\rm fold}$ and $T_4^{\rm fold}$ respectively by \cite[Definition~1]{Kucharski}. Thus the required probability is $U_j+U_j/(2j-1)=p_j$. The last two raises through turn $n$ belong to different players and each implies all earlier raises by that player. Independence of the two hands now gives the product. This argument concerns plans fixed before play, without assuming that successive raises are independent.

Substituting \eqref{eq:asymp} gives the tail equivalent. Dividing the products at consecutive levels gives $p_{n+2}/p_n$, hence the second assertion by \eqref{eq:ratios}. For large $n$ all these one-step probabilities from level $n$ onward lie below a fixed $b\in(q,1)$ and differ from $q$ by at most $K/n$. Telescoping a product of $j$ factors bounds the discrepancy of the conditional survival probabilities by $Kjb^{j-1}/n$ for $j\ge1$. Taking consecutive differences and summing proves the total variation estimate.
\end{proof}

\section{A finite evaluation in associated Heun functions}\label{sec:heun}
The beta series is useful for asymptotics. A different construction replaces the infinite sum for $\rho_4$ by finitely many local function values and derivatives. The key condition is regularity at both ends of an interval.

Extend the sequence backwards using \eqref{eq:rec} at $n=3,2$ and rescale the result to $V_1=1$, naming the rescaled sequence $V_n$. These two auxiliary levels do not describe the opening play. Let $t=V_2$ and put
\[
 Y(x)=\sum_{n\ge1}V_n(-x)^{n-1},\qquad K=(3+t)/2 .
\]
Lemma~\ref{lem:unique} gives analyticity for $|x|<2$. The generating equation is
\begin{equation}\label{eq:gen}
 \LL Y=-K,\quad
 \LL=xD\partial_x^2+(\half-6x-\tfrac92 x^2)\partial_x-(3+5x)/2 .
\end{equation}
Indeed the constant term is $-t/2-3/2$. For $n\ge2$ the coefficient of $x^{n-1}$ is $(-1)^n$ times
\[
 n(n-\half)V_{n+1}+2(n^2-\tfrac14)V_n-(n-1)(n+\half)V_{n-1},
\]
which vanishes. The connection with the moment method is explicit. The formal adjoint $\LL^*$ for Lebesgue measure satisfies
$\LL^*(x^{-1/2}Z)=x^{-1/2}(xDZ''+(1-x^2)Z'/2+xZ/2)$.

For a row $T=(k,g,h,l,b)$ of the array below, let $A_T^\mu(w)$ denote the solution analytic at zero, normalized to $A_T^\mu(0)=1$, of
\begin{align*}
 &w(1-w)(1-kw)y''+
 [g(1-w)(1-kw)-hw(1-kw)-lk w(1-w)]y'\\
 &\hspace{40mm}+(\tfrac52 k w+b)y=\mu .
\end{align*}
This is \cite[Eq.~(12)]{Valent} with association parameter zero and $(\alpha,\beta)=(1,5/2)$. Here $k$ denotes Valent's $k^2$, extended to negative values by the defining equation. The case $\mu=0$ gives ordinary Heun functions. In both rows $g>0$ and $|k|<1$, so the Taylor recursion with forward multiplier $(j+1)(j+g)$ is nonsingular and the series converge for $|w|<1$. Write $e=2-a$.
\[
\begin{array}{c@{\qquad}ccccc}
\toprule T& k&g&h&l&b\\\midrule
 L&-s^2&1/2&d&e&-3s/2\\
 R&s/(2r)&d&1/2&e&-(3+5s)/(4r)\\\bottomrule
\end{array}
\]
Set $H_L=A_L^0(w)$, $J_L=A_L^1(w)-H_L$ and
$H_R=A_R^0(1-w)$, $J_R=A_R^1(1-w)-H_R$. Use
$[f,g]=(fg'-f'g)|_{w=1/2}$, with both derivatives taken in $w$.

\begin{theorem}\label{thm:heun}
Both denominators in the following evaluation are nonzero:
\[
 K=\frac{[H_L,H_R]}{[sJ_L-J_R/(2r),H_R]},\qquad
 \rho_4=\frac{7(87K-143)}{75(5-3K)}.
\]
\end{theorem}
\begin{proof}
Substitution of $x=sw$ and $x=s(1-v)$ into \eqref{eq:gen}, multiplying by $s$ and $1/(2r)$ respectively, gives the two rows. For instance the quotient of the first- and second-derivative coefficients in $\LL$ is
$1/(2x)+d/(x-s)+e/(x+1/s)$. By analytic uniqueness,
\[
 Y(sw)=H_L-KsJ_L=Y(s)H_R-KJ_R/(2r).
\]
Taking determinants against $H_R$ gives the claimed identity after cross multiplication.

A real solution of $\LL f=0$ analytic at both ends of $[0,s]$ must vanish. A positive interior maximum contradicts the equation. At a positive endpoint maximum the equation forces $f'(0)>0$ or $f'(s)<0$, respectively, both impossible. Negation handles minima. Hence $[H_L,H_R]\ne0$ by uniqueness at the midpoint. The displayed matching identity now proves nonvanishing of the first denominator. Finally the auxiliary recurrence gives
$V_3=5(5-3K)/3>0$ and $V_4=7(87K-143)/45$. Their quotient finishes the proof.
\end{proof}

\section{A Lam\'e quadrature}\label{sec:lame}
The positive moments also admit a representation by a classical Lam\'e solution. Set
\[
 u=x/D,\quad G(u)=u(8u^2+4u+1),\qquad
 b(x)=D^{1/4}\left(\frac{x+1/s}{s-x}\right)^{a/2}.
\]
The map sends $(0,s)$ increasingly onto $(0,\infty)$.

\begin{proposition}\label{prop:lame}
Let $L$ be any nonzero solution of
\begin{equation}\label{eq:lame}
 G L''+\tfrac12G'L'+\tfrac14 u L=0
\end{equation}
proportional asymptotically to $u^{-1/4-a/2}$ at positive infinity. With
$I_n=\int_0^s x^{n-3/2}b(x)^{-1}L(x/D)\,\dd x$ one has
$\rho_4=7I_4/(5I_3)$.
\end{proposition}
\begin{proof}
For a solution $Z$ of \eqref{eq:moment}, set $L(u)=b(x)(Z-xZ')$. The identities
\[
 \frac{b'}b=-\frac{x}{2D},\quad
 \frac{\dd u}{\dd x}=\frac{1+x^2}{D^2},\quad
 G(u)=\frac{x(1+x^2)^2}{D^3}
\]
give, using \eqref{eq:moment},
\[
 L'(u)=\frac{bD}{2(1+x^2)}Z'(x),\qquad
 \sqrt G L'=\frac b2\sqrt{x/D}\, Z'.
\]
Differentiating the last expression yields $\sqrt G(\sqrt G L')'=-uL/4$, where the outer derivative is in $u$. This proves \eqref{eq:lame}. The two rows expressing $L,L'$ in $Z,Z'$ have determinant $b^2D/(2(1+x^2))$, positive on the interval. Dividing the cubic by eight gives the algebraic Lam\'e convention of \cite[Sec.~29.2]{DLMF} with $\nu(\nu+1)=-1/8$.

The powers at infinity are $-1/4\pm a/2$. Our $Z$ makes $Z-xZ'$ vanish to order $a$ at $s$, so its transform selects the smaller power. This fixes the solution up to scale. For this normalization integration by parts gives $I_n=(n+1/2)M_n$ since $x^{n-1/2}Z$ vanishes at both endpoints. Now \eqref{eq:exact} gives the stated ratio.
\end{proof}

\section{Limits of hypergeometric reduction}\label{sec:obstruction}
A rational substitution in a Gauss equation constrains the fibers over its three singular values. This principle underlies the classifications in \cite{Maier,Vidunas}. We use local projective orders so that integral shifts in exponents and apparent singularities do not invalidate the obstruction.

\begin{theorem}\label{thm:exclude}
Equation \eqref{eq:moment} has no nonzero Liouvillian solution over $\mathbb C(x)$. Its projective monodromy is not the pullback of that of a Gauss hypergeometric equation by a nonconstant rational map. Here the comparison is on the complement of all singular and branch points, allowing punctures with trivial projective monodromy.
\end{theorem}
\begin{proof}
The local exponent pairs at $0,s,-1/s,\infty$ are
\[
 (0,1/2),\qquad(0,1+a),\qquad(0,1-a),\qquad(-1,1/2).
\]
All differences are nonintegral. Thus the projective orders are $2,\infty,\infty,2$.

\emph{Invariant lines.} An invariant line gives a solution equal to a product of the finite local powers times a polynomial. Indeed dividing by the powers removes each local scalar multiplier. The quotient is entire and of polynomial growth at infinity. The sum of the chosen finite exponents plus the polynomial degree must be $1$ or $-1/2$. The irrational terms must cancel, and choosing both nonzero irrational exponents already contributes two. The only possibility is a linear polynomial. Substitution in \eqref{eq:moment} forces both its coefficients to vanish.

An invariant unordered pair of distinct lines would force the two infinite-order loops to preserve each line, since an element interchanging a pair has projective order two. The other two must both interchange the lines, by the product relation and the previous paragraph. The cover $x=sz^2$ therefore separates the two lines. The deck involution exchanges them. Above each irrational point the two eigenlines have distinct local exponents. Consequently a solution on one line has exponent $1+a$ at one of $\pm1$ and $1-a$ at one of $\pm i/s$, with exponent zero at the other point of each pair. The origin is ordinary in \eqref{eq:W} and growth at infinity is at most quadratic. Removing the two powers as before leaves a constant. With value one at zero the solution must be
\[
 (1\pm z)^{1+a}(1\pm isz)^{1-a}.
\]
Its second derivative at zero has nonzero imaginary part, contradicting \eqref{eq:W}. This excludes an invariant pair. The group is infinite, so the triangular, imprimitive and finite alternatives for virtually solvable projective differential Galois groups \cite[Sec.~1]{Kovacic} all fail already for monodromy. Reduction to normal form uses a scalar exponential of an integral and leaves the projective action unchanged. A single Liouvillian solution would give a Liouvillian basis by reduction of order.

\emph{Degree bound.} Suppose now that a pullback of degree $m$ exists. At index $e$ over a base loop $g$ its projective monodromy is conjugate to $g^e$. All three base elements are nontrivial, since otherwise the base image is cyclic. At least one and at most two have infinite order. If two do, each has a single preimage, totally ramified. By Riemann--Hurwitz the third fiber is unbranched, so $m=2$. In coordinates putting $s,-1/s$ at zero and infinity the other two points must be opposite. Under $x\mapsto(x-s)/(x+1/s)$ their ratio is $-s^2$, a contradiction.

If only one base element has infinite order, its two preimages have equal indices. Indeed their eigenvalue ratios agree up to inversion and are not roots of unity. Hence $m$ is even. Let $p\le p'$ be the finite orders. They cannot both be two, since two involutions generate a virtually cyclic group. The two finite fibers contain at least $m$ points in total by Riemann--Hurwitz, even if there is branching elsewhere. Above order $p$ an index is a multiple of $p$ for a trivial preimage and an odd multiple of $p/2$ for an involution, the latter requiring even $p$. Exactly two involutions occur. Thus
\[
 m\le m/p+m/p'+1\le 5m/6+1,
\]
so $m\le6$. Each finite order is at most $2m$. Listing the partitions of $m=2,4,6$ under these conditions gives
\[
\begin{array}{ccccc}
 m&p&p'&\text{fiber over }p&\text{fiber over }p'\\\midrule
 2&4&4&2&2\\
 4&2&4&2+2&2+2\\
 4&2&4&2+1+1&4\\
 6&2&3&2+2+1+1&3+3 .
\end{array}
\]
For example, at $m=6$ equality is forced in both inequalities, giving $(p,p')=(2,3)$ and both involutions over the first point. At $m=4$ the candidate $(2,3)$ fails since the degree is not divisible by three, leaving $(2,4)$. At $m=2$ the two branch points must give the two involutions unless one fiber consists of two unramified involutions and the other has trivial image, the excluded $(2,2)$ case.

\emph{Location tests.} In the first row $0,\infty$ are the two branch points, forcing $s,-1/s$ to be opposite. In the third row put the totally ramified point at infinity and the irrational pair over zero. Affine changes give $(z^2-1)^2$. The irrational pair is $\{\pm1\}$ and the involution pair is $\{\pm\sqrt2\}$. Their paired cross-ratio is positive in either orientation, whereas the original paired cross-ratio is $-s^2$ or its reciprocal.

In rows two and four send the infinite-order value to infinity, the last fiber to zero and the other value to one. The map is $Q^{m/2}$ for a quadratic rational function $Q$ since every zero and pole has multiplicity $m/2$. Its simple poles are $s,-1/s$. The two involution points form one $Q$-fiber. In row two it is the zero fiber. In row four the two double points above one exhaust two distinct cube roots of unity, leaving the third for the two simple points. Thus $Q(0)=Q(\infty)$, giving
\[
 Q=A+B/(x-1/x+2),\qquad B\ne0.
\]
The critical values are $A+B/(2\pm2i)$, so their offsets from $A$ have ratio $\pm i$. Row two requires $A=0$ and critical values $\pm1$. Row four requires $A$ and the critical values to be the three cube roots of unity, giving offset ratio $\exp(\pm i\pi/3)$. Neither is possible.
\end{proof}

Theorem~\ref{thm:exclude} concerns the equation as a family in $x$. It leaves open more general algebraic correspondences and special identities at individual arguments. In particular it does not exclude an elementary expression for $\rho_4$.

\section{Numerical verification}\label{sec:check}
We describe three checks on $\rho_4$. Composing the 247 maps $f_4,\ldots,f_{250}$ on the two endpoints of $[0,1/2]$ gives a rational enclosure of width less than $10^{-148}$. For \eqref{eq:exact} we used 680 terms with the remainder in Theorem~\ref{thm:beta}. Integer intervals with endpoints on the grid $10^{-245}\mathbb Z$, rounded outwards, give width below $10^{-120}$. Both certify the same first 110 places after the decimal point.

For Theorem~\ref{thm:heun} the local Taylor coefficients $z_i$ have $z_{-1}=0$, $z_0=1$ and obey
\begin{align*}
 (i+1)(i+g)z_{i+1}
 ={}&[(1+k)i(i-1)+((1+k)g+h+lk)i-b]z_i\\
 &{}-k i(i+3/2)z_{i-1}+\mu\mathbf1_{i=0}.
\end{align*}
For $i\ge100$ the sum of the absolute forward multipliers is at most $1.344+8.258/100+2/10000<1.5$ since $|k|<0.172$, $|(1+k)g+h+lk|<8$ and $|b|<2$. Thus $|z_i|\le M(3/2)^i$ by induction with $M=\max_{0\le i\le100}|z_i|(2/3)^i$. After degree $N$ at $1/2$ the value error is bounded by $E=4M(3/4)^{N+1}$ and the derivative error by $2(N+4)E$. For $N=1100$ the resulting interval agrees with the rational enclosure through 100 decimal places. Only the continued fraction uses a single scalar update at each step.

As a separate test, substitution of $b_0,\ldots,b_{13}$ from \eqref{eq:F} in \eqref{eq:rec} cancels the normalized residual through degree 14 exactly in $\mathbb Q(\sqrt2)$. Table~\ref{tab:accuracy} compares asymptotic truncations with backward iteration. The entries are numerical diagnostics. The error estimate for each fixed order follows from Proposition~\ref{prop:asymp}.

\newpage
\begin{table}[!ht]
\centering
\caption{Relative error in $U_n$ after retaining terms through $b_jn^{-j}$.}
\label{tab:accuracy}
\begin{tabular}{rrrrr}\toprule
 $n$ & $j=0$ & $j=4$ & $j=8$ & $j=12$\\\midrule
 10&0.0251&$1.95\times10^{-7}$&$3.32\times10^{-10}$&$5.53\times10^{-12}$\\
 100&0.00257&$1.67\times10^{-12}$&$4.94\times10^{-19}$&$6.63\times10^{-25}$\\
 1000&0.000258&$1.64\times10^{-17}$&$5.13\times10^{-28}$&$6.71\times10^{-38}$\\\bottomrule
\end{tabular}
\end{table}

To check \eqref{eq:play} independently, one may assign each hand interval its first non-raising turn. If the two turns are $i$ and $j$, the deal has $\min(i,j)-1$ raises. Summing products of interval lengths gives Table~\ref{tab:length}. The calculation uses rational backward iteration with either terminal value $0$ or $1/2$ at level 251. For both choices the direct sums agree exactly with the product formula through level 60, with the unexpanded tail assigned to turns beyond that range. The displayed numbers illustrate the approach of the conditional probability to $q=3-2\sqrt2$.

\begin{table}[!ht]
\centering
\caption{Length of play under the specified threshold pattern.}
\label{tab:length}
\begin{tabular}{rrr}\toprule
 $n$ & $\Pr(R\ge n)$ & $\Pr(R\ge n+1\mid R\ge n)$\\\midrule
 4 &$3.00338\times10^{-3}$ & 0.139073\\
 6 &$6.08130\times10^{-5}$ & 0.149987\\
 10 &$3.41728\times10^{-8}$ & 0.158798\\
 20 &$4.37734\times10^{-16}$ & 0.165311\\\bottomrule
\end{tabular}
\end{table}

\end{document}